\documentclass[11pt]{amsart}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[margin=1.2in]{geometry}
\usepackage[colorlinks=true,allcolors=blue]{hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{definition}
\newtheorem{remark}[theorem]{Remark}
\newtheorem{definition}[theorem]{Definition}
\newcommand{\Z}{\mathbb Z}
\newcommand{\R}{\mathbb R}
\newcommand{\mc}{\operatorname{mc}}
\newcommand{\diver}{\operatorname{div}}
\newcommand{\supp}{\operatorname{supp}}
\newcommand{\Ical}{\mathcal I}
\newcommand{\Mcal}{\mathcal M}
\newcommand{\Fcal}{\mathcal F}
\newcommand{\Gam}{\Gamma}
\newcommand{\Fl}{\Fcal}
\newcommand{\Ik}[1][k]{\Ical_{#1}}
\newcommand{\Mk}[1][k]{\Mcal_{#1}}
\newcommand{\cF}{\mathcal F}
\newenvironment{condlist}[1]{\begin{list}{}{%
  \settowidth{\labelwidth}{\textup{#1}}\setlength{\labelsep}{0.5em}%
  \setlength{\leftmargin}{\labelwidth}\addtolength{\leftmargin}{\labelsep}%
  \setlength{\itemsep}{2pt}\setlength{\topsep}{4pt}\setlength{\parsep}{2pt}\setlength{\listparindent}{0pt}}}%
  {\end{list}}
\begin{document}
\title[Integer and modular flow reconfiguration]{Integer and modular flow reconfiguration:
the moduli up to six, chords, and large moduli}
\author{Dave Goel}
\dedicatory{\upshape\footnotesize Version 1.20, October 23, 2026.}

\begin{abstract}
For a finite multigraph $G$ and an integer $k\ge2$, let $\Mcal_k(G)$ be the graph on the nowhere-zero
$\Z_k$-flows of $G$, and $\Ical_k(G)$ the graph on the integer flows $F$ of $G$ with $1\le|F(e)|\le k-1$ on
every edge; a step adds a nonzero constant along one cycle. The Esperet--Hendrey--Lagoutte--Marseloo--Norin--Steiner
(2025) lifting question asks for a proof that $\Ical_k(G)$ is connected whenever $\Mcal_k(G)$ is connected; its
authors write that they do not know how to prove this even for $k=4$. We prove it for $k=2,3,4,5,6$ and every graph, in a
stronger form: reduction modulo $k$ induces a bijection between the components of $\Ical_k(G)$ and of
$\Mcal_k(G)$. We prove the same for every $k$ on the graphs in which every cycle with more than nine edges
has a chord between two vertices that are not neighbors on the cycle. We also prove that $\Ical_k(G)$ is
connected for every bridgeless multigraph $G$ and every $k\ge\mc(G)+2$, where $\mc(G)$ is the largest
number of edges of a cut of $G$; and that scaling by $m$ carries the components of $\Mcal_k(G)$ into
components of $\Ical_{mk}(G)$. With a theorem of Esperet et al.\ on planar graphs, the first result
settles the question for every planar graph and every $k$. The bijection of the components for $k\le6$
holds more generally for the integer and modular kernel vectors of every totally unimodular matrix, with
the circuit vectors as steps, and in this generality it fails at every prime $p\ge7$, for the tensions of a
graph on $2p$ vertices; this does not answer the question for the flows of graphs. For the six moduli
$k=8,9,12,16,18,36$ we prove the bijection of the components for every graph also; this is a short
deduction from a lemma on liftable steps of a companion paper. For the other
$k\ge7$ this paper does not settle the question on arbitrary graphs.
\end{abstract}
\maketitle

\section{Introduction}
Graphs are finite multigraphs; loops and parallel edges are allowed. Let $k\ge2$ be an integer. A
\emph{modular flow} is a nowhere-zero $\Z_k$-flow of $G$, and an \emph{integer $k$-flow} is an integer
circulation $F$ with $1\le|F(e)|\le k-1$ on every edge. A \emph{step} adds a nonzero constant along one
cycle, and it is legal if the result is again a flow of the same kind. $\Mcal_k(G)$ is the graph on the
modular flows and $\Ical_k(G)$ the graph on the integer $k$-flows, with the legal steps as edges. These are
the graphs $\Fcal(G,\Z_k)$ and $\Fcal(G,k)$ of Esperet, Hendrey, Lagoutte, Marseloo, Norin and
Steiner~\cite{EHLMNS}. The exact definitions are in Section~2, for the second part
of the paper in Section~7, and for matrices in Section~12.

\subsection*{The lifting question}
Reduction modulo $k$ maps integer $k$-flows onto modular flows, and an integer step to a modular step or to
equality. So, if $\Ical_k(G)$ is connected, then $\Mcal_k(G)$ is connected; this is Observation~2.5
of~\cite{EHLMNS}. The converse is the Esperet--Hendrey--Lagoutte--Marseloo--Norin--Steiner (2025)
\emph{lifting question}, their Problem~2.6:
\begin{quote}
``Let $G$ be a graph and $k$ be an integer. Prove that if $\mathcal F(G,\Z_k)$ is connected, then
$\mathcal F(G,k)$ is also connected.''
\end{quote}
They write directly after it: ``We do not know how to prove the result even in the case $k=4$.''
Cranston, Li, Su, Wang and Xu state the equivalence of the two connectivity properties as a
conjecture~\cite[Conjecture~A]{CLSWX}.

\subsection*{The results}
\begin{theorem}\label{thm:intro}
Let $G$ be a finite multigraph, and let $k\ge2$ be an integer.
\begin{enumerate}
\item[\textup{(a)}] If $k\le6$, then reduction modulo $k$ induces a bijection between the connected
  components of $\Ical_k(G)$ and of $\Mcal_k(G)$.
\item[\textup{(b)}] Suppose that every cycle of $G$ with more than nine edges has an edge outside the cycle
  joining two distinct vertices that are not neighbors on the cycle. Then the conclusion of \textup{(a)}
  holds for every $k\ge2$. For $k=7$ it holds with nine replaced by twenty-one.
\item[\textup{(c)}] If $G$ is bridgeless and $k\ge\mc(G)+2$, where $\mc(G)$ is the largest number of edges
  of a cut of $G$, then $\Ical_k(G)$ is connected.
\end{enumerate}
\end{theorem}

Part~(a) is Theorem~\ref{thm:smallmod}, part~(b) is Theorem~\ref{thm:main}, and part~(c) is
Theorem~\ref{l:thm:main}. In the cases (a) and (b), $\Ical_k(G)$ is connected if and only if $\Mcal_k(G)$ is
connected; so the implication of the lifting question holds there, for $k=4$ in particular. The statement on the
components says more: $\Mcal_k(G)$ need not be connected (for six parallel edges and $k=3$ it is
not~\cite[Theorem~2.1]{CLSWX}), and then $\Ical_k(G)$ has exactly as many components, and reduction modulo $k$
matches them. In case~(c) the graph $\Mcal_k(G)$ is connected as well, by reduction and lifting
(Lemma~\ref{lem:fibres}); so for these pairs $(G,k)$ both graphs are connected. For simple graphs the
hypothesis of~(b) says that no induced cycle has more than nine edges.

For planar graphs, part~(a) and a theorem of~\cite{EHLMNS} leave no modulus open.

\begin{corollary}\label{cor:planar}
Let $G$ be a planar multigraph, and let $k\ge2$ be an integer. Then $\Ical_k(G)$ is connected if and only
if $\Mcal_k(G)$ is connected.
\end{corollary}
\begin{proof}
For $k\le6$ this follows from Theorem~\ref{thm:intro}\,(a). Let $k\ge7$; we show that both graphs are
connected. As in Section~2, a reconfiguration graph with at most one vertex is regarded as connected. If $G$
has a bridge, then $G$ has no flow of either kind, and both graphs are empty. Suppose that $G$ is
bridgeless. A loop is a cycle, and a step on it changes the value of this loop only, to any other allowed
value; and every cycle that is not a loop lies in one component of $G$. So each of $\Ical_k(G)$ and
$\Mcal_k(G)$ is the Cartesian product of the corresponding graphs of the components of the graph $G$
without its loops, and of one complete graph for each loop. A component without an edge has one flow of
each kind, the empty map. Every other component is a $2$-edge-connected loopless planar graph, and its two
reconfiguration graphs are connected by~\cite[Corollary~5.9]{EHLMNS}. A finite product of nonempty
connected graphs is connected, and a product with an empty factor is empty.
\end{proof}

For $k\ge7$ we prove the statement of the lifting question on arbitrary graphs only at the six moduli $8$, $9$,
$12$, $16$, $18$ and $36$ (Theorem~\ref{t2c:thm:main}; see ``Six more moduli'' below). For the other
$k\ge7$ this paper does not settle it on arbitrary graphs; by Corollary~\ref{cor:planar}, a graph for
which it is not settled here is not planar. The smallest such modulus is $k=7$: by
Corollary~\ref{cor:unitsteps} and Theorem~\ref{thm:short}, the only modular steps that are not treated
there have size $3$ or $4$ and lie on cycles with at least twenty-two edges. That this paper does not
settle a modulus does not mean that it is open: at $k=40$, at $k=48$ and at every multiple $k$ of $4$ with
$k\ge52$ the earlier paper~\cite{GoelOneModulus} proves that both graphs of flows are connected for every
graph with no bridge and no loop (see ``What was known, and two companion papers'' below).

\subsection*{Six more moduli}
For $k=8,9,12,16,18,36$ the conclusion of part~(a) of Theorem~\ref{thm:intro} holds for every graph: this is
Theorem~\ref{t2c:thm:main}. Its proof, in Sections~\ref{t2c:sec:statement} to~\ref{t2c:sec:proofs}, is a
short deduction from a lemma of the earlier paper~\cite{GoelOneModulus} on the steps that can be lifted
\textup{(}its Lemma~1.12\textup{)}: at each of the six moduli, every element other than $0$ is one of the
elements that the lemma names. The six moduli were found in the work on that paper and are not stated in
it. Section~\ref{p1:sec:tools} names the four statements of~\cite[Section~1]{GoelOneModulus} that the
proof uses; their proofs are there. Corollary~\ref{t2c:cor:odd} applies the theorem, with two results of
the companion paper~\cite{GoelEulerian} on the $\Z_k$-flows, to the graphs in which every connected
component has at most eight, at most twelve, or at most twenty-four vertices of odd degree. The theorem
and the corollary make no statement on any other modulus $k\ge7$, and we give no classification of the moduli for which this
deduction works; the modulus $7$ is not one of them \textup{(}Remark~\ref{t2c:rem:seven}\textup{)}.

\subsection*{Totally unimodular matrices}
Part~(a) of Theorem~\ref{thm:intro} is not special to graphs. Let $A$ be a finite integer matrix with
column set $E$ that is \emph{totally unimodular}: each square subdeterminant is $0$, $1$ or $-1$. An
\emph{integer $k$-flow of $A$} is a vector $F\in\Z^E$ with $AF=0$ and $1\le|F_e|\le k-1$ for every $e$, and
a \emph{modular $k$-flow of $A$} is a vector $f\in(\Z_k)^E$ with $Af=0$ in $\Z_k$ and $f_e\ne0$ for every
$e$. A \emph{circuit vector} is an integer vector in the kernel of $A$ whose support is not empty and is
minimal among the supports of the nonzero real kernel vectors, and whose nonzero entries have greatest
common divisor one; its entries are $0$, $1$ and $-1$ (Lemma~\ref{r:lem:decompose}). A step adds a nonzero
multiple of a circuit vector. $\Ical_k(A)$ and $\Mcal_k(A)$ are the graphs on the integer and on the
modular $k$-flows of $A$, with the legal steps as edges. The exact definitions are in Section~12.

\begin{theorem}\label{thm:intro-matrix}
The following two statements hold.
\begin{enumerate}
\item[\textup{(a)}] For every totally unimodular matrix $A$ and every $k\in\{2,3,4,5,6\}$, reduction
  modulo $k$ induces a bijection between the connected components of $\Ical_k(A)$ and of $\Mcal_k(A)$.
\item[\textup{(b)}] For every prime $p\ge7$ there is a totally unimodular matrix $A$, representing the
  tension space of a finite simple graph, for which reduction modulo $p$ does not induce an injection on
  connected components: a component of $\Mcal_p(A)$ with two vertices has lifts in at least two different
  components of $\Ical_p(A)$.
\end{enumerate}
\end{theorem}

Part~(a) is Theorem~\ref{r:thm:small}, and part~(b) is Theorem~\ref{r:thm:failure}. The integer kernels of
totally unimodular matrices are regular chain groups in the sense of Tutte~\cite{Tutte}. If $A$ is the
oriented incidence matrix of a graph $G$, then the flows of $A$ are the flows of $G$ and the circuit vectors
are the signed indicator vectors of the cycles of $G$; so for graphs part~(a) is
Theorem~\ref{thm:intro}\,(a) again. Its proof in Sections~12 to~14 is shorter than the proof in
Sections~3 to~6: it rounds a real vector directly and uses no cut condition and no count of intervals.
This shorter proof is not new for graphs: it is the proof by the lemmas of~\cite{GoelOneModulus}, carried
over to matrices (see ``Relation to our earlier paper'' below).

Part~(b) refutes the bijection of the components in the wider setting; it does not refute the implication
of the lifting question, and it is not a statement on the flows of a graph. Its matrices represent
\emph{tensions}, the vectors of the differences of a vertex potential along the edges, of a graph $H_p$
that consists of two complete graphs on $p$ vertices and of $p(p-2)$ edges between them. This graph
contains $K_5$, so its tension space is not the flow space of a graph (see the remark at the end of
Section~16); and the graph $\Mcal_p(A)$ of the example is not connected, so the example does not even
contradict the statement ``if $\Mcal_p(A)$ is connected, then $\Ical_p(A)$ is connected''. What it shows
is that a proof of the bijection of the components for the flows of all graphs at a prime $p\ge7$ cannot
be a proof for all totally unimodular matrices. Theorem~\ref{thm:intro-matrix} claims nothing for
composite moduli above six, and nothing for the flows of graphs at $k=7$.

\subsection*{What was known, and two companion papers}
Esperet et al.~\cite[Theorem~7.1]{EHLMNS} prove that $\Fcal(G,k)$ is connected at some modulus $k$ for each
loopless $2$-edge-connected graph $G$; the modulus chosen in their proof is $36|E(G)|(|V(G)|+1)$.
For planar graphs they prove more \cite[Corollary~5.9]{EHLMNS}: for every $2$-edge-connected planar graph
$G$, every integer $k\ge7$ and every abelian group $A$ with at least seven elements, the graphs
$\Fcal(G,k)$ and $\Fcal(G,A)$ are connected. So the lifting question was answered for these pairs $(G,k)$; their
Corollaries~5.10 to~5.12 lower the bound $7$ for planar graphs of higher edge-connectivity and for
outerplanar graphs. The graphs of~\cite{EHLMNS} may have multiple edges, but no loop.

The paper~\cite{GoelOneModulus} proves that $\Mcal_k(G)$ and $\Ical_k(G)$ are both connected for every finite
bridgeless loopless multigraph $G$ if $k=40$, if $k=48$, or if $k$ is a multiple of $4$ with $k\ge52$
\cite[Theorem~9.2]{GoelOneModulus}. For one fixed graph $G$ it gives every modulus from a bound on: every
$k\ge\max(48,c(G)+4)$, where $c(G)$ is the number of edges of a longest cycle of $G$, and every $k\ge40$ if
$c(G)\le39$ \cite[Corollary~10.6]{GoelOneModulus}; every $k\ge40$ if $G$ has at most $189$ edges
\cite[Corollary~10.12]{GoelOneModulus} or at most $149$ vertices \cite[Corollary~10.16]{GoelOneModulus}. It
claims nothing for a modulus below $40$ on all graphs, and nothing for a prime modulus on all graphs; but
some statements of the present paper follow from its lemmas, and we say which under ``Relation to our
earlier paper'' below. The
paper~\cite{GoelEulerian} proves the Cranston--Li--Su--Wang--Xu (2026) conjecture~\cite[Conjecture~4.1]{CLSWX}
for the integer flows: both graphs are connected for every graph with all degrees even and every $k\ge4$; and that the implication of the lifting question holds for these graphs for every $k\ge2$.

Part~(c) of Theorem~\ref{thm:intro} is a bound of the same kind as the bound $\max(48,c(G)+4)$
of~\cite{GoelOneModulus}, with another parameter, and neither contains the other. For the complete graph
$K_4$ we have $\mc(K_4)=4$, so (c) gives every $k\ge6$, and~\cite{GoelOneModulus} gives every $k\ge40$. For
the complete bipartite graph $K_{3,n}$ with $n\ge3$ we have $c=6$ and $\mc=3n$, so~\cite{GoelOneModulus}
gives every $k\ge40$, and (c) gives every $k\ge3n+2$. The proof of~(c) uses no base modulus: it uses
Hoffman's circulation theorem and a walk through the regions of a hyperplane arrangement.

\subsection*{More results}
\begin{enumerate}
\item[\textup{(i)}] Every legal modular step on a cycle with at most nine edges has two adjacent integer
  lifts, for every $k\ge3$; for $k=7$ the same holds for at most twenty-one edges
  (Theorem~\ref{thm:short}).
\item[\textup{(ii)}] For every $k\ge3$, every legal modular step of size $1$, $-1$, $2$ or $-2$ has a pair
  of adjacent integer lifts (Corollary~\ref{cor:unitsteps}).
\item[\textup{(iii)}] For $k=2d$ with $d\ge2$ and a legal modular step of size $d$, all integer lifts of
  both endpoints lie in one component of $\Ical_k(G)$ (Lemma~\ref{lem:half}).
\item[\textup{(iv)}] Scaling: if two modular flows lie in one component of $\Mcal_k(G)$ and $F$, $F'$ are
  integer $k$-lifts of them, then $mF$ and $mF'$ lie in one component of $\Ical_{mk}(G)$, for every
  $m\ge2$ (Theorem~\ref{l:thm:scaling}).
\item[\textup{(v)}] If $G$ is connected and bridgeless and $\{e,f\}$ is a cut of $G$, then
  $\Ical_k(G)$ and $\Ical_k(G/e)$ are isomorphic (Lemma~\ref{l:lem:two-cut}).
\end{enumerate}

\subsection*{Relation to our earlier paper}
Several statements of this paper follow from lemmas of the paper~\cite{GoelOneModulus}, which treats
loopless multigraphs, or were obtained together with it. We say here which, so that nothing old is read
as new.

\emph{Part~\textup{(a)} of Theorem~\ref{thm:intro}.} For every $k\ge3$,
\cite[Lemma~1.12\,(a)--(d)]{GoelOneModulus} states that all integer lifts of one modular flow lie in one
component of $\Ical_k(G)$, and that for a legal modular step of size $\pm1$, of size $\pm2$, or of size
$\pm q$ for a divisor $q$ of $k$ with $1\le q<k$, all integer lifts of its two endpoints lie in one
component. For $3\le k\le6$ every nonzero residue is of one of these three kinds. For $k=2$ there is at
most one modular flow, and its integer lifts lie in one component by
\cite[Corollary~1.3 and Lemma~1.4]{GoelOneModulus}. So part~(a) follows from these lemmas for loopless
multigraphs. The paper~\cite{GoelOneModulus} does not state part~(a) and does not name its consequence for
the lifting question. This paper adds to part~(a) the statement with
that consequence, loops, and another proof, by cut conditions and a count of intervals
\textup{(}Sections~3 to~6\textup{)}.

\emph{Theorem~\ref{t2c:thm:main} and Section~\ref{p1:sec:tools}.} The theorem is a deduction from
\cite[Lemma~1.12\,(a)--(e)]{GoelOneModulus}; part~(e) of that lemma is used in this paper for this theorem
only. Section~\ref{p1:sec:tools} names the four statements of Section~1 of~\cite{GoelOneModulus} that the
theorem uses, with their numbers there; it gives no proofs.

\emph{Results~\textup{(ii)}, \textup{(iii)} and~\textup{(v)}.} For loopless multigraphs, result~(ii) is
\cite[Lemmas~1.8 and~1.9]{GoelOneModulus}; the proof of Lemma~1.9 there rounds the vector $(r+\chi_C)/k$, as
the proof of Lemma~\ref{r:lem:two} does here for matrices. Result~(iii) is the case $q=k/2$ of
\cite[Lemma~1.12\,(d)]{GoelOneModulus}. The contraction of an edge of a cut with two edges, result~(v), is
used for flows with values in a group in the proof of the master theorem of
\cite[Section~3]{GoelOneModulus}; here it is stated as an isomorphism of the graphs on the integer flows.

\emph{What is new in this paper.} Part~(b) of Theorem~\ref{thm:intro} in its form for all $k$, which puts
together the result~(i) on short cycles and the chord lemma \textup{(}Lemma~\ref{lem:chord}\textup{)};
part~(c), which is compared with the bound of~\cite{GoelOneModulus} above; and the scaling
statement~(iv), whose proof uses the lemmas on the steps of size $1$ and $2$ again.

\emph{The other statements.} Corollary~\ref{cor:planar}, both parts of Theorem~\ref{thm:intro-matrix} and
result~(i) are not in~\cite{GoelOneModulus}. They were obtained together with that paper, and they are
written up here for the first time; the case $k=7$ of part~(b) follows at once from what was obtained
then.

\subsection*{The proofs in a few lines}
\emph{Small moduli and chords \textup{(}Sections~2 to~6\textup{)}.}
Every modular flow has integer lifts, and all of them lie in one component of $\Ical_k(G)$
(Lemma~\ref{lem:fibres}). So it is enough to show, for one legal modular step $f\to f+c\chi_C$, that some
lift of $f$ and some lift of $f+c\chi_C$ lie in one component. A pair of adjacent lifts whose difference
lies on $C$ exists if and only if one of two cut conditions of Hoffman type holds (Lemma~\ref{lem:pins}).
A cut that violates such a condition meets the cycle $C$ in many intervals, and this needs many edges of
$C$ (Lemma~\ref{lem:interval}). So steps of size $\pm1$,
$\pm2$ always have adjacent lifts, and so has every step on a short cycle. For $k\le5$ there is no other
size. For $k=6$ the size $3$ is treated by a path through other modular flows (Lemma~\ref{lem:half}). A
chord between two vertices that are not neighbors on $C$ splits a step on $C$ into two steps of the same
size on shorter cycles, unless $2c=0$ modulo $k$ (Lemma~\ref{lem:chord}); the case $2c=0$ is the step of
size $k/2$ of Lemma~\ref{lem:half}. This gives~(b) by induction on the length of the cycle.

\emph{Large moduli \textup{(}Sections~7 to~10\textup{)}.} All
integer $k$-flows that are positive on the same orientation lie in one component
(Lemma~\ref{l:lem:positive}). If two strong orientations differ on one edge and $k\ge\mc(G)+2$, then
Hoffman's theorem gives two adjacent integer $k$-flows, one for each orientation
(Lemma~\ref{l:lem:flip}). In a $3$-edge-connected graph the strong orientations are the regions of the
arrangement of the hyperplanes $z(e)=0$ in the space of real circulations, and a segment in general
position joins two regions by crossing one hyperplane at a time (Lemma~\ref{l:lem:chambers}). Loops and
cuts with two edges are removed first (Lemma~\ref{l:lem:two-cut}).

\emph{Scaling \textup{(}Section~11\textup{)}.} For a modular step $f\to f+c\chi_C$ with $1\le c\le k-1$,
the maps $mf+s\chi_C$ are nowhere zero modulo $mk$ for $s=0$, for $s=mc$, and for every $s$ between them
that $m$ does not divide. Consecutive ones differ by a step of size $1$ or $2$, and such steps have
adjacent integer lifts (Lemma~\ref{l:lem:smallsteps}).

\emph{Totally unimodular matrices \textup{(}Sections~12 to~16\textup{)}.} If $x\in[0,1]^E$ and $Ax$ is
integral, then there is $z\in\{0,1\}^E$ with $Az=Ax$ that agrees with $x$ wherever $x$ is integral
(Lemma~\ref{r:lem:round}). This gives the integer lifts of a modular flow, and a lift that takes a given
step of size $\pm1$ or $\pm2$ (Lemmas~\ref{r:lem:fibres} and~\ref{r:lem:two}); the step of size $d$ for
$k=2d$ is treated as in the first part (Lemma~\ref{r:lem:half}). For part~(b) of
Theorem~\ref{thm:intro-matrix}, a nowhere-zero tension modulo $p$ is a proper colouring with $p$ colours up
to a constant, and a step shifts the colours on one side of a minimal cut by a constant
(Lemma~\ref{r:lem:tensions}). In $H_p$ each of the two complete graphs has all $p$ colours and $p$ is
prime, so a step shifts each of them as a whole or not at all. The component of the colouring $c$ of the
example has two vertices, $c$ and the colouring with the first complete graph shifted by $3$. An integer
step between lifts of these two would shift the first complete graph, up to a constant on all vertices, by
an integer $b\equiv3$ modulo $p$ with $|b|\le2p-2$; each of the four such values is excluded by the bounds
on the edges between the two complete graphs.

\subsection*{The parts, and the notation}
Sections~2 to~6, Sections~7 to~11 and Sections~12 to~16 can be read independently, and each part states
its definitions. Section~\ref{p1:sec:tools} and the three sections after it are a fourth part:
Section~\ref{p1:sec:tools} names the statements of~\cite{GoelOneModulus} that this part uses, and the
three sections after it quote them in their own words. The proof of Theorem~\ref{t2c:thm:main} uses
these statements only; Corollary~\ref{t2c:cor:odd} also uses the two results of the companion paper~\cite{GoelEulerian} that it cites. Sections~\ref{t2c:sec:statement} to~\ref{t2c:sec:proofs} write
$\Fcal(G,k)$ and $\Fcal(G,\Z_k)$. The first part
writes $\Ical_k(G)$ and $\Mcal_k(G)$; the second part writes $\Fcal(G,k)$ and $\Fcal(G,\Z_k)$ for the same
two graphs, as~\cite{EHLMNS} does. Two lemmas are stated and proved in both of these parts: Lemma~\ref{l:lem:round}
is Lemma~\ref{lem:round}, and Lemma~\ref{l:lem:fibres} is the first sentence of Lemma~\ref{lem:fibres}.
Hoffman's theorem is stated in the form with supplies and demands in Section~3, and in
the form for circulations in Section~8. The third part writes $\Ical_k(A)$ and $\Mcal_k(A)$ for a matrix
$A$, and all its labels of theorems and lemmas are its own. For the oriented incidence matrix of a graph,
its Lemmas~\ref{r:lem:round}, \ref{r:lem:fibres} and~\ref{r:lem:half} are Lemmas~\ref{lem:round},
\ref{lem:fibres} and~\ref{lem:half} of the first part.

\section{Definitions and statements}
Graphs are finite multigraphs, with loops and parallel edges allowed. A cycle is a connected
2-regular subgraph, including a loop or two parallel edges. Give each edge a reference direction.
For a cycle $C$ with a direction of traversal, $\chi_C$ is $1$ on edges traversed forward,
$-1$ on edges traversed backward, and $0$ elsewhere. The divergence of a map on edges is its
outgoing sum minus its incoming sum at each vertex; a loop cancels in this sum.

For $k\ge2$, a $\Z_k$-flow is an edge map with divergence zero in $\Z_k$; a modular flow
will mean a nowhere-zero $\Z_k$-flow. A circulation has divergence zero at every vertex.
An integer $k$-flow is an integer circulation $F$ with $1\le |F(e)|\le k-1$ on every edge.
Their reconfiguration graphs are
$\Mcal_k(G)$ and $\Ical_k(G)$: a step adds a nonzero constant times $\chi_C$, and both
endpoints must be flows of the specified kind. An integer lift of a modular flow has the
same edge values modulo $k$. Reduction modulo $k$ maps an integer step to a modular step
or to equality. A reconfiguration graph with at most one vertex is regarded as connected.
Our $\Ical_k(G)$ and $\Mcal_k(G)$ are the graphs $\mathcal F(G,k)$ and
$\mathcal F(G,\Z_k)$ of~\cite{EHLMNS}. That paper treats loopless graphs; here loops are allowed.

The lifting question of Esperet et al.~\cite[Problem~2.6]{EHLMNS} asks for a proof that connectivity of
$\Mcal_k(G)$ implies connectivity of $\Ical_k(G)$. They state their belief in this implication
and write immediately after the question: ``We do not know how to prove the result even in
the case $k=4$.'' Cranston et al.\ state as a conjecture~\cite[Conjecture~A]{CLSWX} the equivalence of the
two connectivity properties; the reverse implication follows by reduction and lifting.
We prove the stronger component correspondence for small moduli on all graphs, and for
every modulus on the following structural classes.

A \emph{direct integer lift} of a modular step $f\to f+c\chi_C$ is a pair of adjacent
integer lifts, one of $f$ and one of $f+c\chi_C$, whose difference is supported on $C$.
We say that a lift $F$ \emph{accepts} an integer increment $a$ on $C$ if $F+a\chi_C$ is
an integer $k$-flow. A \emph{$c$-step} means a modular step with increment $c$.

\begin{theorem}\label{thm:smallmod}
For every finite multigraph $G$ and every $k\in\{2,3,4,5,6\}$, reduction modulo $k$
induces a bijection between the connected components of $\Ical_k(G)$ and $\Mcal_k(G)$.
\end{theorem}

\begin{theorem}\label{thm:main}
Suppose every cycle of $G$ with more than nine edges has an edge outside the cycle joining
two distinct vertices that are not neighbors on the cycle. Then, for every $k\ge2$, reduction modulo
$k$ induces a bijection between the connected components of $\Ical_k(G)$ and $\Mcal_k(G)$.
For $k=7$, the same conclusion holds with nine replaced by twenty-one.
\end{theorem}

For simple graphs the hypothesis says that no induced cycle is longer than the stated
bound: a cycle is induced exactly when it has no edge joining two of its nonneighboring
vertices. The explicit nonneighbor-chord condition also applies to multigraphs.
An additional edge parallel
to a cycle edge does not provide the strict shortening used below.

\begin{theorem}\label{thm:short}
Every legal modular step on a cycle of length at most nine has two adjacent integer lifts,
for every $k\ge3$. For $k=7$, the same holds for length at most twenty-one.
\end{theorem}

Our proof for $k=6$ treats increment $3$ by a path between the lifting fibres, without
requiring a direct integer lift of that step. For $k\ge7$, the results of Sections~2 to~6 do not assert the conjecture
for arbitrary graphs; the six composite moduli $8$, $9$, $12$, $16$, $18$, $36$ are treated in Theorem~\ref{t2c:thm:main}.

\section{Lifting facts and prescribed signs}
We include proofs of the lifting facts used below. A possibly-zero $\Z_k$-flow may be
lifted with its zero edges
kept zero.

\begin{lemma}[rounding]\label{lem:round}
If $x:E(G)\to[0,1]$ has integral divergence, there is $z:E(G)\to\{0,1\}$ with the same
divergence and with $z(e)=x(e)$ wherever $x(e)$ is integral.
\end{lemma}
\begin{proof}
The fractional edges, if nonempty, contain a cycle. A fractional loop is already a cycle;
otherwise a vertex cannot have just one incident fractional edge, by integral divergence.
Choose a cycle of fractional edges and one direction of traversal. Add a positive multiple
of its vector $\chi_C$, as far as possible while staying in
$[0,1]$. At least one fractional coordinate becomes integral, and no integral coordinate
changes. Repeat until none is fractional.
\end{proof}

The lifting and connected-fibre assertions are also given in
\cite[Theorem 2.3 and Lemma 5.5]{EHLMNS}, respectively; the numbering is that of its fourth version.

\begin{lemma}\label{lem:fibres}
Every modular flow has an integer lift, and all its integer lifts lie in one component
of $\Ical_k(G)$. A possibly-zero $\Z_k$-flow has an integer lift with absolute values
at most $k-1$ and exactly the same zero edges.
\end{lemma}
\begin{proof}
Represent the modular values by integers $r(e)\in\{0,\ldots,k-1\}$. The vector $r/k$ has
integral divergence. Round it to $z$ by Lemma~\ref{lem:round}; then $F=r-kz$ is a circulation.
If $r(e)=0$, rounding fixes $z(e)=0$. Otherwise $F(e)$ is $r(e)$ or $r(e)-k$, both nonzero
and of absolute value at most $k-1$.

For two lifts $F,F'$ of a nowhere-zero flow, $(F'-F)/k$ is an integer circulation valued
in $\{-1,0,1\}$. Orient its nonzero edges positively and decompose them into edge-disjoint
directed cycles. Adding $k$ successively on those cycles gives intermediate edge values
that are individually old or final, hence are valid integer $k$-flow values.
\end{proof}

We will use the integral supply-and-demand form of Hoffman's circulation theorem;
see~\cite[Section~4.5, Theorems~4.6 and~4.7]{Schrijver}.
Let $\ell,u$ be integer edge bounds with $\ell(e)\le u(e)$ on every edge, and let $b$ be
an integer vertex vector of total zero. An integer map $z$ with $\ell\le z\le u$ and
$\diver(z)=b$ exists if and only if, for every vertex set $U$,
\begin{equation}\label{eq:bounds}
b(U)\le u(\delta^+(U))-\ell(\delta^-(U)).
\end{equation}
Here $\delta^+(U)$ and $\delta^-(U)$ are the edges leaving and entering $U$.
Necessity follows by summing the divergence over $U$. For sufficiency put
$d=b-\diver(\ell)$ and give each original edge capacity $u-\ell$.
Add a source $s$, an arc $s\to v$ of capacity $d(v)$ for each $d(v)>0$, and an arc
$v\to t$ of capacity $-d(v)$ to a new sink $t$ for each $d(v)<0$.
Write $M=\sum_{d(v)>0}d(v)$. The cut with source side $\{s\}\cup U$ has capacity
$(u-\ell)(\delta^+(U))+M-d(U)$. Thus all these cuts have capacity at least $M$ exactly
when $d(U)\le(u-\ell)(\delta^+(U))$, which expands to~\eqref{eq:bounds}.
An integral maximum flow of value $M$ saturates the added arcs; its restriction $w$ to
the original edges has divergence $d$, so $z=\ell+w$ is the required map.
The complement of $U$ gives the lower inequality. In particular, the criterion forces
the sum of $b$ on each connected component to be zero.
Loops impose no divergence constraint and are chosen independently.

Fix a legal step $f\to f+c\chi_C$, where $c$ is represented by an integer in
$\{1,\ldots,k-1\}$. Choose reference directions along $C$, and let
$r(e)\in\{1,\ldots,k-1\}$ represent $f$. Put
\[
b=\diver(r)/k,\qquad H=\{e\in E(C):r(e)>k-c\},\qquad
L=\{e\in E(C):r(e)<k-c\}.
\]
No cycle edge has residue $k-c$. Every integer lift of $f$ is $r-kz$, with $z$ a
$0/1$ map of divergence $b$.

\begin{lemma}\label{lem:pins}
A lift accepting the integer increment $c$ exists if and only if
\begin{equation}\label{eq:pos}
b(U)\le |\delta^+(U)|-|H\cap\delta^-(U)|\quad\hbox{for every }U.
\end{equation}
A lift accepting $c-k$ exists if and only if
\begin{equation}\label{eq:neg}
b(U)\le |\delta^+(U)\setminus L|\quad\hbox{for every }U.
\end{equation}
If neither exists, no direct integer lift of the step exists.
\end{lemma}
\begin{proof}
For increment $c$, the lift is forced to be $r-k$ on $H$, while either lift works on $L$. This pins $z=1$ on $H$. Apply~\eqref{eq:bounds} with $\ell=1_H,u=1_E$.
For increment $c-k$, the lift is forced to be $r$ on $L$ and is free on $H$; pin $z=0$
there and take $\ell=0,u=1_{E\setminus L}$.

Any direct integer increment congruent to $c$ has magnitude at most $2k-2$, so besides
$c$ and $c-k$ only $c+k$ and $c-2k$ are possible. The first is impossible when $H$ is
nonempty; when $H$ is empty, increment $c$ is already available. The second is impossible
when $L$ is nonempty; when $L$ is empty, increment $c-k$ is already available.
\end{proof}

\section{Intervals of a violating cut}
\begin{lemma}\label{lem:interval}
If a lift accepting $c$ does not exist, then $c\ge3$ and
\[
|H|\ge2\left\lceil\frac{k}{c-2}\right\rceil.
\]
If a lift accepting $c-k$ does not exist, then $k-c\ge3$ and
\[
|L|\ge2\left\lceil\frac{k}{k-c-2}\right\rceil.
\]
\end{lemma}
\begin{proof}
A violating set $U$ for~\eqref{eq:pos} satisfies
$b(U)\ge |\delta^+(U)|-|H\cap\delta^-(U)|+1$, because all quantities are integers.
Multiply by $k$ and substitute the divergence of $r$. Rearrangement gives
\begin{equation}\label{eq:profit}
k\le \sum_{e\in H\cap\delta^-(U)}(k-r(e))
-\sum_{e\in\delta^+(U)}(k-r(e))
-\sum_{e\in\delta^-(U)\setminus H}r(e).
\end{equation}
Every contribution of a crossing edge outside $C$ is negative. Unless $U\cap V(C)$ is empty or all of
$V(C)$, it is a union of vertex intervals along $C$. Each interval has one entering
cycle edge $e$ and one leaving cycle edge $e'$. Its contribution to the right side is
\[
\begin{cases}
r(e')-r(e),&e\in H,\\
r(e')-r(e)-k,&e\in L.
\end{cases}
\]
It is positive only when both boundary edges are in $H$ and $r(e')>r(e)$. Such a
contribution is at most $(k-1)-(k-c+1)=c-2$. Thus $c\le2$ permits no violation.
Otherwise at least $\lceil k/(c-2)\rceil$ positive intervals are required.
Their boundary edges are pairwise distinct and each interval uses two edges of $H$.
If $U$ contains all or none of the cycle vertices, there is no positive contribution,
so that case cannot violate~\eqref{eq:pos} either. This also deals with a loop cycle.
For the assertion about $L$, reverse the cycle and its reference directions, replacing
the cycle residues by $r'=k-r$ and the increment by $c'=k-c$. The new wrap set is
$H'=L$. A lift accepting $k-c$ on the reversed cycle is precisely a lift accepting
$c-k$ on the original cycle, so the first assertion applies.
\end{proof}

\begin{corollary}\label{cor:unitsteps}
For every $k\ge3$, every legal modular step of increment $1,-1,2$ or $-2$ has a direct
integer lift.
\end{corollary}
\begin{proof}
For increments $1,2$, Lemma~\ref{lem:interval} excludes a violating cut for
\eqref{eq:pos}. Reverse the cycle for increments $-1,-2$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:short}]
If neither direct lift exists, Lemma~\ref{lem:interval} implies $3\le c\le k-3$ and
\begin{equation}\label{eq:length}
|E(C)|\ge 2\left\lceil\frac{k}{c-2}\right\rceil
+2\left\lceil\frac{k}{k-c-2}\right\rceil.
\end{equation}
Each ceiling is at least two. They cannot both equal two: their denominators would each
be at least $k/2$, but those denominators sum to $k-4$. Their sum is therefore at least
five, giving length at least ten. For $k=7$, the only remaining increments are $3,4$;
the two terms in~\eqref{eq:length} are fourteen and eight, giving length at least twenty-two.
\end{proof}

\section{The half-modulus step}
We treat the half-modulus increment separately before applying the chord induction.

\begin{lemma}\label{lem:half}
Let $k=2d$ with $d\ge2$. For every legal modular step $f\to f+d\chi_C$, all integer lifts
of both endpoints lie in one component of $\Ical_k(G)$.
\end{lemma}
\begin{proof}
Reduce $f$ modulo $d$ to a possibly-zero flow $w$, and let $E_0$ be its zero edges.
No edge of $C$ lies in $E_0$, since its value would be $d$ and the proposed step would
create zero. By Lemma~\ref{lem:fibres}, choose an integer $d$-lift $W$ of $w$ with exactly
the zero set $E_0$. Reverse reference directions outside $E_0$ so that $1\le W\le d-1$.
This proof uses these new reference directions, including for $\chi_C$; they need not
agree with the traversal of $C$.

Call a nowhere-zero $\Z_{2d}$-flow a state if it reduces to $w$ modulo $d$. Every state
agrees with $f$ on $E_0$, where the only possible nonzero value is $d$.
For any state $h$, the quotient $(h-W)/d$ is a possibly-zero $\Z_2$-flow. Its
nonzero support is even, so an Eulerian orientation gives an integer circulation $J$
with values in $\{-1,0,1\}$ and that reduction modulo two. Then $F=W+dJ$ is an integer
$2d$-lift of $h$. On $E_0$ it has value $d$ or $-d$; outside $E_0$ it is nonzero modulo
$d$ and lies within the required bounds.

Let $O$ be a cycle outside $E_0$ directed positively in the chosen reference directions.
Then $h-d\chi_O$ is another state, and $F-d\chi_O$ is an integer $2d$-flow: its values on
$O$ lie in $[1-2d,d-1]$ and are nonzero modulo $d$. Therefore every such step between states has
an adjacent pair of integer lifts.

The integer circulation $2W-\chi_C$ is supported outside $E_0$ and strictly positive
there, because $2W\ge2$ and $\chi_C\in\{-1,0,1\}$. Decompose it, with multiplicity,
into directed cycle vectors positive in the reference orientation. Subtract $d$ on
these cycles successively, starting at $f$. All states stay nonzero modulo $d$ outside
$E_0$ and unchanged on $E_0$. The total change is
$-d(2W-\chi_C)\equiv d\chi_C\pmod{2d}$. Each state step has adjacent integer lifts by
the previous paragraph, and connected fibres join these steps into the required path.
\end{proof}

\section{Chords and component correspondence}
\begin{proof}[Proof of Theorem~\ref{thm:smallmod}]
For $k=2$ there is at most one nowhere-zero modular flow, and Lemma~\ref{lem:fibres}
joins its integer lifts. For $k=3$, the nonzero residues are $1,-1$; for $k=4$, they
are $1,-1,2$; and for $k=5$, they are $1,-1,2,-2$.
Corollary~\ref{cor:unitsteps} therefore gives two adjacent integer lifts for every
modular step in these cases.
For $k=6$, it handles $1,-1,2,-2$, while the remaining residue $3=k/2$ is handled by
Lemma~\ref{lem:half}. Thus every modular step connects its integer lifting fibres in
one component. Lifts exist and fibres are connected by Lemma~\ref{lem:fibres}; conversely
integer paths project to modular walks. This gives the component bijection, including
empty flow spaces.
\end{proof}

\begin{lemma}\label{lem:chord}
Let $f\to f+c\chi_C$ be a legal modular step, and let $e$ be an edge outside $C$ joining
two distinct nonneighboring vertices of $C$. If $2c\ne0$ modulo $k$, the step is a sequence of
two legal $c$-steps on strictly shorter cycles.
\end{lemma}
\begin{proof}
Orient the two cycles $C_1,C_2$ formed by the chord so that $\chi_C=\chi_{C_1}+\chi_{C_2}$.
In either proposed first step, each old-cycle edge has its initial or final value;
the only possible zero is on the chord. Write $s$ for its value in $f$, in either fixed
direction along the chord. Its two possible values after the first step are $s+c$ and $s-c$.
They cannot both be zero unless $2c=0$. Choose a legal first step; the second reaches
the prescribed endpoint. The nonneighbor assumption makes both cycles strictly shorter.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
For $k=2$ there is at most one nowhere-zero modular flow, and its integer lifts are
connected by Lemma~\ref{lem:fibres}. Let $k\ge3$. We prove by induction on the support-cycle
length that every modular step has all its integer lifts in one component.
The short cycles are covered by Theorem~\ref{thm:short} and the connected fibres of
Lemma~\ref{lem:fibres}. A nonzero increment with $2c=0$
is possible only for even $k$, and then $c=k/2$; Lemma~\ref{lem:half} applies.
Every other long step has the required nonneighbor chord. Lemma~\ref{lem:chord} expresses
it as two shorter steps; induction and the connected fibre at the intermediate modular
flow join their integer lifts. This proves the induction.

Every modular vertex has integer lifts and every fibre is connected. Every modular
edge now connects its two fibres in one integer component. Conversely an integer path
projects to a modular walk. These facts give the claimed bijection on components,
including empty flow spaces. At $k=7$ use the short-cycle bound twenty-one instead.
\end{proof}

\section{Statement and definitions}
Graphs are finite multigraphs; loops and parallel edges are allowed. A cycle is a connected
2-regular subgraph, including a loop or two parallel edges. Choose a reference direction
for every edge. For a cycle $C$ with a direction of traversal, $\chi_C$ is $1$ on edges
traversed forward, $-1$ on edges traversed backward, and $0$ elsewhere. The divergence
of an edge map is its outgoing sum minus its incoming sum at each vertex. A loop cancels
in this difference. A \emph{circulation} has divergence zero at every vertex.

For an integer $k\ge2$, an \emph{integer $k$-flow} is an integer circulation $F$ with
$1\le |F(e)|\le k-1$ on every edge. The graph $\Fcal(G,k)$ has these flows as vertices;
two are adjacent if their difference is $a\chi_C$ for an integer $a\ne0$ and a cycle
$C$ with a direction of traversal. Thus both endpoints of a step must be integer $k$-flows.
All flows use the same reference directions. These flows are the nowhere-zero $k$-flows
of~\cite{EHLMNS}, whose step definition agrees: a circulation supported on one cycle is
constant along its traversal. A reconfiguration graph with at most one vertex is regarded
as connected; the convention for the empty case agrees with~\cite{EHLMNS}.

Write $\delta_G(S)$ for the edges with exactly one endpoint in $S\subseteq V(G)$, and set
\[
\mc(G)=\max_{S\subseteq V(G)}|\delta_G(S)|.
\]
Loops belong to no cut. A graph is \emph{bridgeless} if no edge is a bridge; it need not
be connected. A graph is \emph{3-edge-connected} if it is connected, has at least two
vertices, and every nonempty proper vertex set has a cut of size at least three.

\begin{theorem}\label{l:thm:main}
Let $G$ be a finite bridgeless multigraph. For every integer $k\ge\mc(G)+2$,
the integer flow reconfiguration graph $\Fcal(G,k)$ is connected.
\end{theorem}

Esperet et al.~\cite[Theorem~7.1]{EHLMNS} prove connectedness at some modulus for each
loopless 2-edge-connected graph $G$; the modulus chosen in their proof is
$36|E(G)|(|V(G)|+1)$. Theorem~\ref{l:thm:main} supplies every modulus at or above the
stated threshold, and
$\mc(G)\le |E(G)|$. The threshold still depends on $G$; it is not a universal constant.

\section{Positive orientations and one-edge flips}
On a loopless graph, the \emph{positive orientation} $D_F$ of a nowhere-zero real circulation $F$ directs
each edge in the direction in which its value is positive. Working with coordinates
along an orientation $D$ is just a change of reference directions, not a change in the
definition of adjacency. An orientation is \emph{strong} if its directed graph is
strongly connected.

\begin{lemma}\label{l:lem:positive}
For a connected loopless graph, an orientation is strong if and only if it has a real
circulation positive on every edge. For every integer $k\ge2$ and every fixed orientation
$D$ of a loopless graph $G$, all integer $k$-flows with positive orientation $D$ lie in
one component of $\Fcal(G,k)$.
\end{lemma}
\begin{proof}
In a strong orientation every arc lies on a directed cycle. Summing one such cycle vector
for every arc gives a positive integer circulation. Conversely, a positive circulation
has arcs in both directions across every nonempty cut, by conservation; on a connected
graph this implies strong connectivity.

Let $F,H$ be integer $k$-flows positive along $D$. Their difference $H-F$ is an integer
circulation. Orient its nonzero coordinates positively and decompose it into unit
directed cycles, with multiplicity. In the original coordinates these cycle vectors
have no cancellation on any edge. Adding them successively to $F$ leaves each edge value
between $F(e)$ and $H(e)$, hence in $[1,k-1]$. Every addition is a legal integer step.
\end{proof}

We use Hoffman's circulation criterion and its integrality assertion
\cite[Section~4.5, Theorems~4.6 and~4.7, respectively]{Schrijver}: for integer bounds $\ell(e)\le u(e)$
on every arc of a directed graph, there is an integer circulation $x$ with
$\ell\le x\le u$ if and only if, for every vertex set $S$,
\begin{equation}\label{l:eq:hoffman}
\ell(\delta^-(S))\le u(\delta^+(S)).
\end{equation}
Here $\delta^-(S)$ and $\delta^+(S)$ are the entering and leaving arcs, respectively,
and a map applied to an edge set means its sum on that set.

\begin{lemma}[one-edge flip]\label{l:lem:flip}
Let $G$ be connected and loopless, and let $D,D'$ be strong orientations differing only
on one edge $a$. If $k\ge\mc(G)+2$, then there are adjacent integer $k$-flows whose
positive orientations are $D$ and $D'$, respectively.
\end{lemma}
\begin{proof}
Write $a=v\to u$ in $D$, so $a=u\to v$ in $D'$. A simple directed path $P$ from $v$ to
$u$ in $D'$ cannot use $a$, whose tail in $D'$ is $u$: a simple path cannot leave
its final vertex and later return to it.
Thus $P$ is also a directed path in $D-a$. Let $C$ traverse $P$ from $v$ to $u$ and then
$a$ from $u$ to $v$.

Seek a circulation positive along $D$ with lower bound $1$ on every edge and upper bounds
\[
U(a)=1,\qquad U(e)=k-3\ (e\in E(P)),\qquad
U(e)=k-1\ (e\notin E(P)\cup\{a\}).
\]
The existence of two strong orientations differing on $a$ implies that $G$ has at least
two vertices and a cycle, so $\mc(G)\ge2$ and $k\ge4$; these bounds are nonempty.

For a set $S$ with a nonempty cut, let $i$ and $o$ count the arcs of $D$ entering and
leaving $S$. Put $d=i+o=|\delta_G(S)|\le\mc(G)$. Since $D$ is strong, $i,o\ge1$.
If $a$ does not leave $S$, then
\[
U(\delta^+(S))-i\ge(k-3)o-i=(k-2)o-d\ge k-2-d\ge0.
\]
If $a$ leaves $S$, then $o\ge2$, because $D'$ is also strong. Hence
\[
\begin{split}
U(\delta^+(S))-i
&\ge1+(k-3)(o-1)-i\\
&=(k-2)(o-1)+2-d\ge k-d\ge0.
\end{split}
\]
Empty cuts satisfy the condition automatically. Thus~\eqref{l:eq:hoffman} supplies an
integer circulation $F$ within the displayed bounds.

In coordinates along $D$, put $F'=F+2\chi_C$. The value on $a$ changes from $1$ to $-1$;
each value on $P$ increases by $2$ and remains in $[3,k-1]$; all others stay unchanged.
Thus both maps are integer $k$-flows, their difference is one cycle step, and the positive
orientation of $F'$ is exactly $D'$.
\end{proof}

\section{Connecting the orientations}
\begin{lemma}\label{l:lem:chambers}
In a loopless 3-edge-connected graph with at least two vertices, any two strong
orientations are joined by a sequence of strong orientations in which consecutive
orientations differ on a single edge.
\end{lemma}
\begin{proof}
Fix reference directions and let $Z\subseteq\R^{E(G)}$ be the vector space of real
circulations. For each edge $e$ put $H_e=\{z\in Z:z(e)=0\}$. Because $e$ lies on a cycle,
$H_e$ is a proper hyperplane of $Z$. For distinct edges $e,f$, the graph $G-f$ is
bridgeless: a bridge there would give a cut of size at most two in $G$. Thus $G-f$ has a
cycle through $e$. Its vector is in $H_f$ but not $H_e$, so these hyperplanes are distinct.

The nonempty sign regions of $Z\setminus\bigcup_e H_e$ correspond exactly to strong
orientations, by Lemma~\ref{l:lem:positive}. Each region is an open convex cone in $Z$.
Choose a point in each of two prescribed regions. Perturb the first point within its
region so that the segment to the second point avoids every intersection $H_e\cap H_f$,
$e\ne f$. This is possible because each such intersection has codimension two: the
first endpoints whose segment meets it lie in a proper linear subspace spanned by that
intersection and the second point. A finite union of proper subspaces cannot cover an
open region. The segment now crosses the hyperplanes one at a time. At each crossing
only one coordinate sign changes, giving the desired sequence of orientations.
\end{proof}

\begin{proof}[Theorem~\ref{l:thm:main} for loopless 3-edge-connected graphs]
Take any two integer $k$-flows $F,H$. Their positive orientations are strong by
Lemma~\ref{l:lem:positive}. Join the orientations by Lemma~\ref{l:lem:chambers}.
At each one-edge flip, Lemma~\ref{l:lem:flip} supplies adjacent integer flows with the
two prescribed orientations. Lemma~\ref{l:lem:positive} joins any chosen representatives
within an intervening orientation, as well as the first and last representatives to
$F,H$. Concatenating these paths joins $F$ to $H$.
\end{proof}

\section{Loops and two-edge cuts}
\begin{lemma}\label{l:lem:two-cut}
Let $G$ be connected and bridgeless, and suppose $\delta_G(S)=\{e,f\}$. For every $k\ge2$,
restriction to the remaining edges after contracting $e$ gives an isomorphism
$\Fcal(G,k)\cong\Fcal(G/e,k)$.
\end{lemma}
\begin{proof}
The edge $e$ is not a loop. A circulation of $G/e$ extends uniquely to a circulation of
$G$: choose the value on $e$ to restore conservation at one original endpoint, after
which conservation at the other follows from that at the contracted vertex. Summing
conservation over $S$ shows that the value on $e$ equals the value on $f$, up to the fixed
sign of their reference directions. Thus the extension is nonzero and has the required
absolute bound on $e$. This proves a bijection of integer $k$-flows.

A cycle of $G$ uses either both cut edges or neither, since it crosses any cut an even
number of times. If it avoids them, it lies on one
side of the cut and remains a cycle after contraction. If it uses them, contracting $e$
shortens it to a cycle, possibly a loop when the cycle consists of $e,f$.
Conversely, in $(G/e)-f$ the identified vertex is the only possible meeting point of
the two original sides. A simple cycle avoiding $f$ cannot visit that vertex twice, so
it stays on one side and lifts to a cycle avoiding $e$. A cycle using $f$ must return
through that vertex; splitting the vertex and inserting $e$ gives a cycle of $G$.
These correspondences are inverse. They preserve each cycle-step coefficient: in the
reverse direction, the cycle vector of the lifted cycle is the unique extension of the
cycle vector in $G/e$. By linearity and uniqueness, the difference of the extended flows
has this same coefficient. Hence the flow bijection preserves adjacency in both directions.
\end{proof}

\begin{proof}[Completion of the proof of Theorem~\ref{l:thm:main}]
First suppose $G$ is connected. A loop has an independent nonzero integer value in
$\{-(k-1),\ldots,-1,1,\ldots,k-1\}$. Any two such values are joined by one loop step,
so deleting a loop removes a nonempty complete-graph factor from the Cartesian product
description of $\Fcal(G,k)$.

Repeatedly delete loops and contract one edge of a two-edge cut.
Both operations preserve connectedness. Deleting a loop changes no cut; every cut after
an edge contraction lifts to a cut of the same size before contraction, keeping the two
endpoints of the contracted edge on the same side. Thus neither operation creates a
bridge or increases $\mc$. Each operation decreases the number of edges, so the process
terminates at a connected loopless graph $G_0$ with no cut of size one or two.
It has one vertex and no edge, or is 3-edge-connected; also $\mc(G_0)\le\mc(G)$.

If $G_0$ has no edge, its reconfiguration graph has one vertex. Otherwise the case just
proved applies, since $k\ge\mc(G)+2\ge\mc(G_0)+2$. Transfer connectedness back through
Lemma~\ref{l:lem:two-cut} and the loop factors.

Finally, for a graph with several connected components, the reconfiguration graph is
the Cartesian product of their reconfiguration graphs, since every cycle lies in one
component. Each component has maximum cut at most $\mc(G)$, so the connected case applies
to every factor. An empty factor makes the whole graph empty, which is connected by our
convention; otherwise a finite product of connected graphs is connected.
\end{proof}

\begin{remark}
A bridge has value zero in every circulation, by conservation across its cut. Thus a
graph with a bridge has no nowhere-zero integer flow, and its reconfiguration graph is
empty. The same connectivity conclusion therefore holds trivially for all finite multigraphs under
the convention stated above.
\end{remark}

\section{Scaling modular components}
A nowhere-zero $\Z_k$-flow is an edge map with nonzero values and divergence zero in
$\Z_k$. Its reconfiguration graph $\Fcal(G,\Z_k)$ uses the same cycle-step definition,
with increments in $\Z_k\setminus\{0\}$. An integer lift of such a flow is an integer
$k$-flow with the same values modulo $k$.

\begin{theorem}\label{l:thm:scaling}
Let $G$ be any finite multigraph, and let $k,m\ge2$ be integers. Suppose $f,f'$ lie in
one component of $\Fcal(G,\Z_k)$, and $F,F'$ are integer $k$-lifts of $f,f'$, respectively.
Then $mF$ and $mF'$ lie in one component of $\Fcal(G,mk)$.
\end{theorem}

This statement concerns the scaled original flows. It does not assert connectedness of
all integer $mk$-flows, or connectedness of the original lifts at modulus $k$.
We give the lifting details used in its proof.

\begin{lemma}\label{l:lem:round}
If $x:E(G)\to[0,1]$ has integral divergence, there is a map $z:E(G)\to\{0,1\}$ with
the same divergence, agreeing with $x$ on all its integral coordinates.
\end{lemma}
\begin{proof}
If a fractional edge is a loop, it is already a cycle. Otherwise every vertex incident
with a fractional edge has at least two fractional edge ends: exactly one would contradict
integral divergence. Thus, whenever fractional edges remain, they contain a cycle.
Choose a direction on a cycle of fractional edges and add a positive multiple of its
cycle vector until some coordinate becomes integral, keeping all coordinates in $[0,1]$.
No already integral coordinate changes. Repetition proves the claim.
\end{proof}

\begin{lemma}\label{l:lem:fibres}
Every nowhere-zero $\Z_K$-flow has an integer $K$-lift, and all its integer $K$-lifts lie
in one component of $\Fcal(G,K)$, for every $K\ge2$.
\end{lemma}
\begin{proof}
Represent the residues by $r(e)\in\{1,\ldots,K-1\}$. The map $r/K$ has integral
divergence. Round it to $z$ by Lemma~\ref{l:lem:round}; then $r-Kz$ is an integer
circulation, with every value either $r(e)$ or $r(e)-K$, and is an integer $K$-lift.

For two such lifts $H,H'$, the map $(H'-H)/K$ is a circulation with values in
$\{-1,0,1\}$. Direct its nonzero edges positively and decompose them into edge-disjoint
directed cycles. Adding $K$ on these cycles successively gives only old or final edge
values at each stage, so all intermediate maps are integer $K$-flows.
\end{proof}

\begin{lemma}\label{l:lem:smallsteps}
For $K\ge3$, every legal modular step with increment $1$ or $2$ has a pair of adjacent
integer $K$-lifts, one at each endpoint.
\end{lemma}
\begin{proof}
Choose reference directions along its cycle $C$, and write the initial residues as
$r(e)\in\{1,\ldots,K-1\}$. For increment $1$, legality excludes $r(e)=K-1$ on $C$.
Either representative $r(e)$ or $r(e)-K$ therefore remains nonzero and within the integer
$K$-flow bounds after adding $1$. Thus every integer lift accepts this step, and such
a lift exists by Lemma~\ref{l:lem:fibres}.

For increment $2$, legality excludes $r(e)=K-2$ on $C$. Apply Lemma~\ref{l:lem:round}
to $x=(r+\chi_C)/K$, which lies in $[0,1]^{E(G)}$ and has integral divergence.
The rounded map $z$ has the same divergence as $r/K$ and has $z(e)=1$ wherever
$e\in E(C)$ and $r(e)=K-1$. Thus $H=r-Kz$ is an integer $K$-lift with value $-1$ on
those edges. Adding $2$ changes them to $1$. Every other cycle residue is at most
$K-3$; either of its representatives remains nonzero and within the bounds after
adding $2$. Consequently $H+2\chi_C$ is the required adjacent integer lift.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{l:thm:scaling}]
Multiplication by $m$ gives an injective homomorphism $\Z_k\to\Z_{mk}$, so $mf$ is
nowhere zero. The integer flow $mF$ is an integer $mk$-lift of it, since
$m|F(e)|\le m(k-1)<mk$; the same holds for $mF'$.

It suffices to handle one modular step $f'=f+c\chi_C$, represented by an integer
$1\le c\le k-1$. In $\Z_{mk}$ consider
\[
g_s=mf+s\chi_C,\qquad 0\le s\le mc.
\]
If $m$ does not divide $s$, then on $C$ every value is congruent to $s$ or $-s$ modulo
$m$, and is nonzero; outside $C$ the nonzero values of $mf$ are unchanged.
The endpoints $g_0=mf$ and $g_{mc}=mf'$ are also nowhere zero.
Take the increasing list consisting of $0,mc$ and all intermediate integers not divisible
by $m$. Consecutive entries differ by $1$ or $2$, since $m\ge2$. This gives a modular
path from $mf$ to $mf'$ whose increments are all $1$ or $2$.

Lemma~\ref{l:lem:smallsteps}, with $K=mk\ge4$, supplies adjacent integer lifts at every
step. Lemma~\ref{l:lem:fibres} joins the choices within each intermediate fibre, and joins
the endpoint choices to $mF,mF'$. At an intermediate vertex of a longer modular path,
the witnesses from the two incident steps lie in the same fibre over its scaled flow;
that fibre is connected. Thus the one-step constructions concatenate without choosing
integer $k$-lifts of the intermediate modular flows. A path of length zero is covered
by the same connected-fibre lemma.
\end{proof}

\section{Setting and statements}
Let $A$ be a finite integer matrix with column set $E$. It is \emph{totally
unimodular} if each square subdeterminant is $0$, $1$, or $-1$.
An integer $k$-flow of $A$, for $k\ge2$, is a vector $F\in\Z^E$ with
$AF=0$ and $1\le |F_e|\le k-1$ for every $e\in E$.
A modular $k$-flow is a vector $f\in(\Z_k)^E$ with $Af=0$ in $\Z_k$
and $f_e\ne0$ for every $e$.
A \emph{circuit vector} is a primitive integer vector in $\ker A$ with
nonempty support minimal under inclusion among supports of nonzero real
kernel vectors. Primitivity means that its nonzero coordinates have greatest
common divisor one. Such a vector is determined up to sign by its support.
For a totally unimodular matrix its coordinates belong to $\{-1,0,1\}$,
as proved below.

Let $\Ical_k(A)$ and $\Mcal_k(A)$ have the integer and modular $k$-flows,
respectively, as vertices. Two vertices are adjacent when their difference is
a nonzero scalar multiple of a circuit vector, with the scalar taken over
$\Z$ or $\Z_k$, respectively. A step is legal only if both endpoints are
vertices. Reduction modulo $k$ sends an integer step to a modular step or to
equality. A graph with at most one vertex is regarded as connected.
When $E$ is empty, the empty vector is the unique flow of either kind.

\begin{theorem}\label{r:thm:small}
For every totally unimodular matrix $A$ and every $k\in\{2,3,4,5,6\}$,
reduction modulo $k$ induces a bijection between the connected components of
$\Ical_k(A)$ and $\Mcal_k(A)$.
\end{theorem}

\begin{theorem}\label{r:thm:failure}
For every prime $p\ge7$ there is a totally unimodular matrix $A$ representing
the tension space of a finite simple graph for which reduction modulo $p$
does not induce an injection on connected components. In fact a component
of $\Mcal_p(A)$ with two vertices has lifts in at least two different
components of $\Ical_p(A)$.
\end{theorem}

The integer kernels considered here are regular chain groups in Tutte's
sense~\cite{Tutte}: every minimal nonzero support carries a kernel vector
whose nonzero coefficients are $1$ or $-1$.
Oriented incidence matrices give the graphic flow setting; our integer
$k$-flows are the nowhere-zero $k$-flows of Esperet et al.~\cite{EHLMNS}.
For these matrices, Theorem~\ref{r:thm:small} recovers the graph component
correspondence through six, with a shorter proof using rounding directly
instead of a cut and interval argument. The implication from modular
connectedness to integer connectedness for graph flows is the lifting question
of Esperet et al.~\cite[Problem~2.6]{EHLMNS}. Theorem~\ref{r:thm:small} gives a stronger
statement in a broader setting at these small moduli. Theorem~\ref{r:thm:failure}
does not refute that question for graphs: its examples are tension spaces,
and their modular reconfiguration graphs are themselves disconnected.

\section{Rounding and conformal circuits}
Negating a column of $A$ and the corresponding flow coordinate preserves
total unimodularity and both reconfiguration graphs. We use these coordinate
reorientations freely.

\begin{lemma}[Rounding]\label{r:lem:round}
Suppose $A$ is totally unimodular, $x\in[0,1]^E$, and $Ax$ is integral.
There is $z\in\{0,1\}^E$ with $Az=Ax$ and $z_e=x_e$ on every coordinate
where $x_e$ is integral.
\end{lemma}
\begin{proof}
The nonempty bounded polytope defined by these equalities and $0\le z\le1$
has a vertex. Its constraint matrix consists of rows of $A$, their negatives,
and signed coordinate rows, and is totally unimodular. At a vertex a full-rank
square subsystem of active constraints determines the coordinates. Its
determinant is $1$ or $-1$ and its right-hand side is integral, so that vertex
is integral. The assertion is immediate for the empty coordinate set.
\end{proof}

A real vector $u$ is \emph{conformal to} $Y$ if
$\supp(u)\subseteq\supp(Y)$ and $u_eY_e>0$ for every $e\in\supp(u)$.

\begin{lemma}\label{r:lem:decompose}
Every circuit vector of a totally unimodular matrix has nonzero coordinates
in $\{-1,1\}$. Every integer vector $Y\in\ker A$ is a sum of circuit
vectors, all supported on $\supp(Y)$ and conformal to $Y$.
\end{lemma}
\begin{proof}
The kernel restricted to a circuit support is one-dimensional: two
independent vectors on that support could be linearly combined to cancel
one coordinate without cancelling them all, contrary to minimality.
Thus on a circuit support of size $s$, the columns have rank $s-1$.
Choose $s-1$ independent rows of this restricted matrix. Every remaining
row is a linear combination of them, so their kernel is the kernel of the
full restricted matrix. The cofactor formula
gives a nonzero kernel vector whose coordinates are its signed maximal
minors. Minimality of the circuit implies that none of these coordinates
vanishes. Total unimodularity therefore makes them all $1$ or $-1$.
For a singleton circuit the column is zero and the assertion is immediate.

For the decomposition, restrict to $\supp(Y)$ and reorient so that $Y$ is
positive there. Choose a nonzero nonnegative real kernel vector with minimal
support. Its support is a circuit: otherwise a kernel direction on a proper
subset of that support could be added or subtracted until a coordinate
vanishes, leaving a nonzero nonnegative vector of smaller support.
The corresponding positive circuit vector has value $1$ on its support.
Subtract it from $Y$. The result is nonnegative and integral, and its
coordinate sum strictly decreases. Repetition terminates at zero.
\end{proof}

\begin{lemma}[Lifts and fibres]\label{r:lem:fibres}
Every modular $k$-flow has an integer $k$-lift, and all its integer lifts are
in one component of $\Ical_k(A)$. More generally a possibly-zero modular
kernel vector has an integer lift of absolute values at most $k-1$ with
exactly the same zero coordinates.
\end{lemma}
\begin{proof}
Choose residues $r_e\in\{0,\ldots,k-1\}$. Then $Ar/k$ is integral.
Round $r/k$ to a binary vector $z$ by Lemma~\ref{r:lem:round} and put
$F=r-kz$. This has $AF=0$. A zero residue forces $z_e=0$, whereas a nonzero
residue gives $F_e=r_e$ or $r_e-k$, both nonzero and within the bound.

For two lifts $F,F'$ of a nowhere-zero modular vector, $(F'-F)/k$ is a
kernel vector with coordinates in $\{-1,0,1\}$. Its conformal decomposition
from Lemma~\ref{r:lem:decompose} consists of circuit vectors with disjoint
supports. Adding $k$ times these vectors successively changes each coordinate
once from its old value to its final value. Every intermediate vector is an
integer $k$-flow.
\end{proof}

\section{Small steps and half-modulus steps}
\begin{lemma}\label{r:lem:two}
For $k\ge3$, the two endpoints of every legal modular step of increment
$1,-1,2$, or $-2$ have adjacent integer lifts.
\end{lemma}
\begin{proof}
Reorient so that its circuit vector $\gamma$ is $1$ on its support $C$,
and choose residues $r_e\in\{1,\ldots,k-1\}$.
For increment $1$, legality excludes $r_e=k-1$ on $C$. Both possible
integer representatives $r_e,r_e-k$ then accept the increment without
becoming zero or exceeding the bound. Any integer lift works.

For increment $2$, let $x=(r+\gamma)/k$. This belongs to $[0,1]^E$ and
$Ax=Ar/k$ is integral. Round it to binary $z$ and set $F=r-kz$.
If $e\in C$ has $r_e=k-1$, then $x_e=1$, so $z_e=1$; the step changes
$F_e=-1$ to $1$. Legality excludes residue $k-2$ on $C$.
On every remaining coordinate of $C$, $r_e\le k-3$, and either integer
representative accepts $+2$. Thus $F,F+2\gamma$ are adjacent integer lifts.
Reverse the circuit vector for the negative increments.
\end{proof}

\begin{lemma}\label{r:lem:half}
Let $k=2d$ with $d\ge2$. For every legal modular step
$f\to f+d\gamma$, all integer lifts of its two endpoints belong to one
component of $\Ical_{2d}(A)$.
\end{lemma}
\begin{proof}
Let $w=f\pmod d$ and let $E_0$ be its zero coordinates.
Choose an integer $d$-lift $W$ with exactly that zero set by
Lemma~\ref{r:lem:fibres}. No coordinate of $\supp(\gamma)$ lies in $E_0$:
there the only nonzero value of $f$ could be $d$, and the proposed step would
make it zero. Reorient outside $E_0$ so $1\le W_e\le d-1$ there.

Call a nowhere-zero modular $2d$-flow $g$ a state if it reduces to $w$
modulo $d$. On $E_0$ each state has value $d$, so agrees with $f$.
For an integer representative $\widetilde g$, write $\widetilde g-W=dq$.
Then $dAq\equiv0\pmod{2d}$, so $Aq\equiv0\pmod2$; changing the
representative changes $q$ by an even vector. Thus $(g-W)/d$ is a
well-defined modular $2$-kernel vector.
Lift it to an integer kernel vector $J\in\{-1,0,1\}^E$, preserving its
zero coordinates. Then $F=W+dJ$ is an integer $2d$-lift of $g$.
On $E_0$ it has value $d$ or $-d$; elsewhere it is nonzero modulo $d$
and lies in $[1-d,2d-1]$.

Let $\eta$ be a circuit vector supported outside $E_0$ and positive in
this orientation. Then $g-d\eta$ is another state. The lift $F$ above
accepts $-d\eta$: its affected values afterward lie in $[1-2d,d-1]$
and remain nonzero modulo $d$. Thus every such state step has adjacent
integer lifts.

The integer kernel vector $Y=2W-\gamma$ vanishes on $E_0$ and is strictly
positive elsewhere, since $W_e\ge1$ and $\gamma_e\in\{-1,0,1\}$.
Decompose $Y$ into positive circuit vectors by Lemma~\ref{r:lem:decompose}.
Starting at $f$, subtract $d$ on these circuits successively. All states
stay legal, and the total change is
\[
-dY=-2dW+d\gamma\equiv d\gamma\pmod{2d}.
\]
Each state step has adjacent integer lifts; connected fibres concatenate
them into a path between the endpoint fibres.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{r:thm:small}]
At $k=2$ there is at most one nowhere-zero modular vector, and its fibre
is connected. At $k=3,4,5$ every nonzero increment is among $\pm1,\pm2$,
so Lemma~\ref{r:lem:two} handles every legal modular edge.
At $k=6$ it handles $1,2,4,5$, while Lemma~\ref{r:lem:half} handles $3$.
Thus every modular vertex has a lift, every fibre is connected, and every
modular edge joins its two fibres in one integer component. Conversely,
integer paths reduce to modular walks. These facts give the component
bijection, also when the flow spaces are empty.
\end{proof}

\section{Tensions as totally unimodular kernels}
For a connected loopless graph $H$, an integer tension is the vector of oriented
differences of an integer vertex potential, taken up to a constant.
The modular definition uses vertex potentials in $\Z_k$.
A nowhere-zero modular tension is therefore a proper $k$-colouring up to
a constant. The integer bound requires all edge differences to have
absolute values in $\{1,\ldots,k-1\}$.

\begin{lemma}\label{r:lem:tensions}
The integer and modular tension spaces of a connected loopless graph
with at least two vertices are kernels of one
totally unimodular integer matrix. Their circuit steps are exactly shifts
by a constant on one side of a bond.
\end{lemma}
\begin{proof}
Let $D$ be the oriented incidence matrix of $H$ with one row deleted,
and partition its columns into a spanning tree $\mathcal T$ and the
remaining edges $\mathcal N$.
The square matrix $D_{\mathcal T}$ has determinant $\pm1$, by leaf elimination.
Put $B=D_{\mathcal T}^{-1}D_{\mathcal N}$. An edge vector $v$ is a tension exactly when
$v_{\mathcal N}=B^T v_{\mathcal T}$, over both the integers and $\Z_k$,
because $D_{\mathcal T}^{-1}$
is integral. Hence the tension matrix is $[-B^T\ I]$.

The incidence matrix is totally unimodular: in any square submatrix a
column with at most one nonzero permits determinant expansion, while if
every column has two nonzeros their signs are opposite and the row sum
is zero. For equally sized row and column index sets $I,J$ of $B$,
replace the tree columns in positions $I$ of $D_{\mathcal T}$ by the
columns of $D_{\mathcal N}$ indexed by $J$, obtaining $R$.
The matrix $D_{\mathcal T}^{-1}R$ is an identity matrix with those columns
replaced by columns of $B$. Expanding along its unchanged identity columns
gives $\det R/\det D_{\mathcal T}=\pm\det B[I,J]$.
Since $R$ consists of columns of $D$, this determinant is $0$ or $\pm1$.
Thus $B$ is totally unimodular; transposition
and adjoining identity columns show the same for $[-B^T\ I]$.

The minimal nonzero tension supports are bonds. Indeed, a nonconstant real
potential has a nonempty level cut contained in its tension support, so
minimal support must be a minimal nonempty cut. In a connected graph a
nonempty cut is inclusion-minimal exactly when both induced sides are
connected; such a cut is a bond. Conversely, when both sides
of a cut are connected, any potential with differences supported on that
cut is constant on each side. Its primitive tension vector is the signed
indicator of the bond. Its scalar multiples shift one side by a constant.
\end{proof}

\section{Failure at each prime from seven on}
\begin{proof}[Proof of Theorem~\ref{r:thm:failure}]
Fix a prime $p\ge7$. Let $S=\{s_i:i\in\Z_p\}$ and
$T=\{t_i:i\in\Z_p\}$ each induce a complete graph.
Insert a cross edge $s_it_j$ exactly when
$1-j+i\notin\{0,3\}$ modulo $p$.
This defines a connected simple graph $H_p$ with $2p$ vertices and
$p(p-1)+p(p-2)=2p^2-3p$ edges. By Lemma~\ref{r:lem:tensions} its tension
space has a totally unimodular kernel representation $A$.

Define colours $c(s_i)=-i$ and $c(t_j)=1-j$ in $\Z_p$.
The cross-edge differences $c(t_j)-c(s_i)$ exhaust all residues except
$0$ and $3$. Consequently $c$ and $c'=c+3\mathbf1_S$ are proper colourings,
and shifting $S$ by $3$ is a legal bond move.

We first show that their modular tension component has exactly two vertices.
In any proper colouring of a $K_p$ block, the colours exhaust $\Z_p$.
Suppose a legal move by $a\ne0$ modulo $p$ shifts a subset of that block
whose colour set is $U$. Avoiding collisions with unchanged vertices
requires $U+a\subseteq U$, hence $U+a=U$. Primality implies $U$ is empty
or all of $\Z_p$. Thus each block is shifted wholly or not at all.
Modulo a global constant, every nontrivial move shifts $S$ only.
Relative to $c$, such a shift is proper only at offsets $0$ and $3$.
These are distinct tensions, so the component is exactly $\{c,c'\}$.

We show that no integer move joins a lift of $c$ to a lift of $c'$.
Its reduction is a nontrivial modular move, since $c\ne c'$.
An integer bond step and its nontrivial reduction have exactly the same
support. The block argument therefore makes its side $S$ or $T$.
Shifting $T$ by an integer is, up to a global constant, shifting $S$ by
its negative. Thus the move shifts $S$ by an integer $b\equiv3\pmod p$.
A crossing edge changes its difference by $b$;
both endpoint differences have absolute value at most $p-1$, so
$|b|\le2p-2$. Therefore
\[
b\in\{3,\ 3-p,\ 3+p,\ 3-2p\}.
\]
For a lift with vertex heights $h$, an initial cross difference of residue
$\rho\in\{1,\ldots,p-1\}\setminus\{3\}$ is $\rho$ or $\rho-p$; after the move
it decreases by $b$.

If $b=3$, the edges of residues $1$ and $2$ must use their positive
representatives. Thus
\[
h(t_i)=h(s_i)+1,\qquad h(t_{i-1})=h(s_i)+2,
\]
giving $h(t_{i-1})=h(t_i)+1$ for every index. Summing around $\Z_p$
is impossible.

If $b=3-p$, edges of residues $4$ and $5$ must use their negative
representatives. Both classes exist because $p\ge7$. They give
\[
h(t_{i-3})=h(s_i)+4-p,\qquad
h(t_{i-4})=h(s_i)+5-p.
\]
Again successive $t$-heights increase by $1$ cyclically, a contradiction.

If $b=3+p$, every initial cross difference would have to be at least $4$;
a residue-$1$ edge cannot have that value. If $b=3-2p$, every initial
cross difference would have to be at most $2-p$; a residue-$(p-1)$ edge,
whose possibilities are $p-1$ and $-1$, cannot have that value.
This excludes all four shifts.

Both modular tensions have integer lifts: choose their height representatives
in $\{0,\ldots,p-1\}$. Any integer path between the fibres would reduce
to a modular walk inside $\{c,c'\}$ and would contain a first step crossing
between these fibres, which has just been excluded. Hence the component map
is not injective.
\end{proof}

\begin{remark}[Scope of the obstruction]
The modular tension graph in this example is not connected as a whole.
For example, negate all the colours of $c$. The differences inside either
clique are then negated and are not those of $c$ or $c'$, since $p$ is odd.
This gives a modular tension outside their two-vertex component.
Thus the example does not disprove the weaker assertion that modular
connectedness implies integer connectedness for tensions.
It does show that a universal proof of the stronger component correspondence
at $7$ cannot apply to every totally unimodular kernel.
These examples are not graphic: $H_p$ contains $K_5$, so its cycle matroid
has an $M(K_5)$ minor and is not cographic by~\cite[Corollary~10.3.5]{Oxley};
equivalently, its bond matroid is not graphic. A proof for graphic flows
by the stronger component-correspondence route must exclude these examples.
Theorems~\ref{r:thm:small} and~\ref{r:thm:failure} give correspondence through
six and failure at every prime from seven on. In particular, six is the
largest endpoint of a universal initial interval of moduli; no claim is
made about all composite moduli above six.
\end{remark}

\section{Liftable steps: the tools from the companion paper}\label{p1:sec:tools}
The proof of Theorem~\ref{t2c:thm:main} uses four statements of Section~1 of~\cite{GoelOneModulus}, with
their numbers there: the definition of a liftable step \cite[Definition~1.7]{GoelOneModulus}, the lemma on
liftable steps \cite[Lemma~1.12]{GoelOneModulus}, the multiplier lemma \cite[Lemma~1.11]{GoelOneModulus} and
the divisor extension \cite[Theorem~1.5]{GoelOneModulus}. Part~(d) of that Lemma~1.12 rests on its
Lemma~1.10, and its part~(e) rests on its Lemma~1.11 and so on its Theorem~1.5. The proofs are in
\cite[Section~1]{GoelOneModulus}, which states its own definitions. Its words agree with those of
Section~2: a \emph{move} there is a step here, and $\Mcal_k(G)$ and $\Ical_k(G)$ are the two graphs of
flows of this paper; its boundary is the negative of the divergence of Section~2, and the flows are the
same. Its Corollary~1.3 is the lifting theorem of Tutte in the form of \cite[Theorem~2.3]{EHLMNS}, and its
Lemma~1.4 is \cite[Lemma~5.5]{EHLMNS}. Sections~\ref{t2c:sec:statement} to~\ref{t2c:sec:proofs} quote
the definition and the lemma in their own words.

\section{Six composite moduli: statements and credit}\label{t2c:sec:statement}
\noindent\textbf{Conventions.}
All graphs are finite; loops and parallel edges are allowed. Let
$k\ge 3$ be an integer, and fix a reference direction of every edge of
a graph $G$. A nowhere-zero $\Z_k$-flow gives every edge a value other
than $0$ in $\Z_k$ such that at every vertex the sum of the values that
leave is equal to the sum of the values that enter. An integer $k$-flow
gives every edge an integer $F(e)$ with $1\le |F(e)|\le k-1$, with the
same condition at every vertex. A cycle is a connected subgraph in
which every vertex has degree two; a loop is a cycle. A \emph{step}
adds a constant other than $0$ along one direction of one cycle (it is
subtracted on the edges whose reference direction is against this
direction); the result must be a flow of the same kind. The graph
$\cF(G,\Z_k)$ has the nowhere-zero $\Z_k$-flows of $G$ as its vertices,
and the graph $\cF(G,k)$ has the integer $k$-flows of $G$ as its
vertices; in both, two flows are adjacent if one comes from the other
by a step. These are the graphs $\cF(G,\Z_k)$ and $\cF(G,k)$ of
\cite{EHLMNS}, with a loop counted as a cycle, and the graphs
$\Mcal_k(G)$ and $\Ical_k(G)$ of the other sections of this paper and of \cite{GoelOneModulus}. A graph of
flows with no vertex or with one vertex counts as connected. The graph
$G$ is \emph{$\Z_k$-flow-connected} if $\cF(G,\Z_k)$ is connected, and
\emph{$k$-flow-connected} if $\cF(G,k)$ is connected. The
\emph{reduction} of an integer $k$-flow is the nowhere-zero $\Z_k$-flow
of its values modulo $k$, and an \emph{integer lift} of a nowhere-zero
$\Z_k$-flow $f$ is an integer $k$-flow whose reduction is $f$.

\smallskip\noindent\textbf{The problem and the credit.}
Reduction modulo $k$ maps the integer $k$-flows onto the nowhere-zero
$\Z_k$-flows, by the lifting theorem of Tutte
\cite[Theorem 2.3]{EHLMNS}, and the reduction of a step of $\cF(G,k)$
is a step of $\cF(G,\Z_k)$ or changes nothing. So, if $\cF(G,k)$ is
connected, then $\cF(G,\Z_k)$ is
connected \cite[Observation 2.5]{EHLMNS}. The lifting question \cite[Problem~2.6]{EHLMNS}
asks for a proof of the converse, and \cite[Conjecture~A]{CLSWX}
states the equivalence. Part~(a) of Theorem~\ref{thm:intro} proves the
equivalence, in the form of a bijection of the components, for
$k\le 6$ and every graph, and Section~1 notes that for the graphs with no
loop and for $3\le k\le 6$ this follows from parts (a) to (d) of the
lemma on liftable steps \cite[Lemma 1.12]{GoelOneModulus}. Part (e) of
that lemma is not used
there. With part (e) the same deduction works at six more moduli; this
is the content of these sections. All tools are from
\cite{GoelOneModulus}: its Definition~1.7 and its Lemma~1.12, whose part
(e) rests on its Lemma~1.11 and its Theorem~1.5. The six moduli were
found in the work on that paper and are not stated in it; these
sections write the deduction out. The deduction is short, and all its
tools are in that paper; Section~\ref{p1:sec:tools} names them.

\begin{theorem}\label{t2c:thm:main}
Let $k$ be one of $8$, $9$, $12$, $16$, $18$, $36$, and let $G$ be a
graph. Then reduction modulo $k$ induces a bijection between the
connected components of $\cF(G,k)$ and the connected components of
$\cF(G,\Z_k)$. In particular $\cF(G,k)$ is connected if and only if
$\cF(G,\Z_k)$ is connected.
\end{theorem}

\begin{corollary}\label{t2c:cor:odd}
Let $t$ and $k$ be integers, and let $G$ be a graph in which every
connected component has at most $t$ vertices of odd degree. Then $G$
is $k$-flow-connected in each of these cases:
\begin{itemize}
\item[(a)] $t=8$ and $k$ is $8$, $9$ or $12$;
\item[(b)] $t=12$ and $k$ is $16$ or $18$;
\item[(c)] $t=24$ and $k=36$.
\end{itemize}
\end{corollary}

Theorem~\ref{t2c:thm:main} and Corollary~\ref{t2c:cor:odd} say
nothing on any other modulus: not that the statement of the theorem
holds there, and not that it fails; for $k\le 6$ the statement of the
theorem is part~(a) of Theorem~\ref{thm:intro}. We give no classification of the
moduli for which this proof works.
No statement is made on a finite abelian group that is not cyclic.

\section{The liftable residues}\label{t2c:sec:liftable}
Let $k\ge 3$. An element $z\ne 0$ of $\Z_k$ is \emph{liftable}
\cite[Definition 1.7]{GoelOneModulus} if for every graph $G$ with no loop
and every step from a nowhere-zero $\Z_k$-flow $f$ to a nowhere-zero
$\Z_k$-flow $g$ that adds $z$ along a direction of a cycle, all integer
lifts of $f$ and all integer lifts of $g$ lie in one connected
component of $\cF(G,k)$.

\begin{lemma}[{\cite[Lemma 1.12]{GoelOneModulus}}]\label{t2c:lem:liftable}
Let $k\ge 3$.
\begin{itemize}
\item[(a)] Every nowhere-zero $\Z_k$-flow of a graph $G$ with no loop
has an integer lift, and all its integer lifts lie in one connected
component of $\cF(G,k)$.
\item[(b)] $1$ and $-1$ are liftable.
\item[(c)] $2$ and $-2$ are liftable.
\item[(d)] $q$ and $-q$ are liftable for every divisor $q$ of $k$ with
$1\le q<k$.
\item[(e)] Let $k=mq$ with integers $m,q\ge 2$, and let $c$ be an
integer that is invertible modulo $k$, with $c\equiv 1$ modulo $m$ and
modulo $q$. If $z$ is liftable, then $cz$ is liftable.
\end{itemize}
\end{lemma}
The lemma is quoted in the words of these sections; it is \cite[Lemma~1.12]{GoelOneModulus}, which
is proved there. The last sentence of
part (e) of \cite[Lemma 1.12]{GoelOneModulus}, a special case for the
moduli $4p$ with an odd prime $p$, is not repeated here and is not
used.

\begin{proposition}\label{t2c:prop:all}
Let $k$ be one of $8$, $9$, $12$, $16$, $18$, $36$. Then every element
$z\ne 0$ of $\Z_k$ is liftable.
\end{proposition}
\begin{proof}
If $z$ is liftable by part (b), (c) or (d) of
Lemma~\ref{t2c:lem:liftable}, then $-z$ is liftable by the same part.
In every use of part (e) below, the element $z$ is liftable by part
(b), (c) or (d); so $-z$ is liftable also, and with $cz$ the element
$c(-z)=-(cz)$ is liftable. So for each $k$ it is enough to show, for
every integer $j$ with $1\le j\le k/2$, that $j$ or $-j$ is liftable
modulo $k$. In each case we name $m$, $q$ and the numbers $c$ of part
(e); each $c$ is $1$ modulo $m$ and modulo $q$ and has no common factor
with $k$. All congruences are modulo $k$.

$k=8$, with $m=2$, $q=4$, $c=5$. Part (b) gives $1$, part (c) gives
$2$, part (d) gives $4$. Part (e) with $z=-1$ gives $-5\equiv 3$.

$k=9$, with $m=q=3$, $c=4$. Part (b) gives $1$, part (c) gives $2$,
part (d) gives $3$. Part (e) with $z=1$ gives $4$.

$k=12$, with $m=2$, $q=6$, $c=7$. Part (b) gives $1$, part (c) gives
$2$, part (d) gives $3$, $4$ and $6$. Part (e) with $z=-1$ gives
$-7\equiv 5$.

$k=16$, with $m=q=4$ and $c=5$, $9$, $13$. Part (b) gives $1$, part
(c) gives $2$, part (d) gives $4$ and $8$. Part (e) gives, with $c=5$
and $z=1$, the element $5$; with $c=5$ and $z=-2$, the element
$-10\equiv 6$; with $c=9$ and $z=-1$, the element $-9\equiv 7$; with
$c=13$ and $z=-1$, the element $-13\equiv 3$.

$k=18$, with $m=3$, $q=6$ and $c=7$, $13$. Part (b) gives $1$, part
(c) gives $2$, part (d) gives $3$, $6$ and $9$. Part (e) gives, with
$c=7$ and $z=1$, the element $7$; with $c=7$ and $z=-2$, the element
$-14\equiv 4$; with $c=13$ and $z=-1$, the element $-13\equiv 5$; with
$c=13$ and $z=2$, the element $26\equiv 8$.

$k=36$, with $m=q=6$ and $c=7$, $13$, $19$, $25$, $31$. Part (b)
gives $1$, part (c) gives $2$, part (d) gives $3$, $4$, $6$, $9$, $12$
and $18$. Part (e) gives, with $c=7$: for $z=1$ the element $7$, for
$z=2$ the element $14$, for $z=-3$ the element $-21\equiv 15$, for
$z=-4$ the element $-28\equiv 8$; with $c=13$: for $z=1$ the element
$13$, for $z=-2$ the element $-26\equiv 10$, for $z=4$ the element
$52\equiv 16$; with $c=19$ and $z=-1$ the element $-19\equiv 17$; with
$c=25$ and $z=-1$ the element $-25\equiv 11$; with $c=31$ and $z=-1$
the element $-31\equiv 5$.

In each of the six cases every integer from $1$ to $k/2$ is named.
\end{proof}

\section{The proofs of the theorem and of the corollary}\label{t2c:sec:proofs}
\begin{proof}[Proof of Theorem~\ref{t2c:thm:main}]
First let $G$ have no loop. Reduction modulo $k$ maps an integer
$k$-flow to a nowhere-zero $\Z_k$-flow, and it maps a step of
$\cF(G,k)$ to a step of $\cF(G,\Z_k)$ or to equality. So it maps each
connected component of $\cF(G,k)$ into one connected component of
$\cF(G,\Z_k)$. By Lemma~\ref{t2c:lem:liftable}(a) every nowhere-zero
$\Z_k$-flow has an integer lift; so every component of $\cF(G,\Z_k)$
contains the reduction of an integer $k$-flow. Let $F$ and $F'$ be
integer $k$-flows whose reductions $f$ and $f'$ lie in one component of
$\cF(G,\Z_k)$, and let $f=f_0,f_1,\dots,f_r=f'$ be a path of
$\cF(G,\Z_k)$. If $r=0$, then $F$ and $F'$ are integer lifts of one
flow, and they lie in one component of $\cF(G,k)$ by
Lemma~\ref{t2c:lem:liftable}(a). Let $r\ge 1$. For every $i$ the step
from $f_{i-1}$ to $f_i$ adds an element $z\ne 0$ of $\Z_k$ along a
direction of a cycle, and $z$ is liftable by
Proposition~\ref{t2c:prop:all}. So all integer lifts of $f_{i-1}$ and
all integer lifts of $f_i$ lie in one component of $\cF(G,k)$. So all
integer lifts of $f_0,\dots,f_r$ lie in one component, and $F$ and $F'$
are among them. So two components of $\cF(G,k)$ with reductions in the
same component of $\cF(G,\Z_k)$ are equal. This is the bijection.

Now let $G$ have loops, and let $G^\circ$ be $G$ without its loops. A
loop adds its value to both sums at its vertex; so the flows of $G$ of
either kind are the flows of $G^\circ$ of that kind together with one
allowed value on each loop: one of the $2(k-1)$ integers $j$ with
$1\le |j|\le k-1$, or one of the $k-1$ elements other than $0$ of
$\Z_k$. A loop is a cycle, and no other cycle contains a loop. A step
on a loop changes the value of this loop only, to any other allowed
value; every other step is a step of $G^\circ$ and keeps the values of
the loops. So the connected components of $\cF(G,k)$ are the sets of
all flows of $G$ whose part on $G^\circ$ lies in one given component of
$\cF(G^\circ,k)$, and the same holds for $\cF(G,\Z_k)$ and
$\cF(G^\circ,\Z_k)$. Reduction modulo $k$ commutes with the passage to
the part on $G^\circ$. So the bijection for $G^\circ$ gives the
bijection for $G$.

The last sentence of the theorem follows: a graph is connected if and
only if it has at most one connected component.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{t2c:cor:odd}]
(a) By \cite[Corollary 86.2]{GoelEulerian} the graph $\cF(G,\Z_k)$ is
connected for every $k\ge 6$. (b) and (c) By
\cite[Theorem 82.1]{GoelEulerian}, for integers $r\ge 4$ and $k\ge 3r-2$, a
graph in which every connected component has at most $2r$ vertices of
odd degree is $\Z_k$-flow-connected; use $r=6$, where $3r-2=16$, for
$k=16$ and $k=18$, and $r=12$, where $3r-2=34$, for $k=36$. In each
case Theorem~\ref{t2c:thm:main} gives that $\cF(G,k)$ is connected.
\end{proof}

\begin{remark}\label{t2c:rem:seven}
The modulus $7$ is not among the six. The number $7$ is a prime; so
part (d) of Lemma~\ref{t2c:lem:liftable} names only $q=1$ there, and
part (e) has no case. So parts (b) to (e) name only $\pm 1$ and
$\pm 2$ modulo $7$. This says nothing on the truth of the statement of
Theorem~\ref{t2c:thm:main} for $k=7$.
\end{remark}

\section*{Acknowledgments}
This work was done overwhelmingly by AI models and supervised by the author. The models were Anthropic's Claude
and OpenAI's ChatGPT. The author takes full responsibility for the paper.

\end{document}